\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\DeclareMathOperator{\tr}{tr}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\wind}{\operatorname{wind}}
\newcommand{\eps}{\varepsilon}

\hypersetup{pdftitle={CGI 1.0 — An Integer Miscellany. From Six Chains to Four Heights},pdfsubject={Complex Geometry of Integers (CGI 1.0)}}
\title[CGI 1.0 --- An Integer Miscellany]{CGI 1.0 --- An Integer Miscellany\\[2pt]
\large From Six Chains to Four Heights}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the fifty-fourth paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
Six paths give two events of weight $1/2$ whose intersection has weight
$-1/6$. Two based loops distinguish all positive words and lose an
explicit word with inverses. Two windows of sixteen integers have the same winding number
$-14$, yet the spacing between twin-prime centres drops from twelve
to six. Weighted integrals over two circles enclosing no integers
recover the centres. We give fifteen short observations
on the integer version of the complex geometry of integers, including
examples on rational extensions, sign data and changes of variable.
The final example compares three and four heights on a fixed interval.
An explicit error bound separates the four-height measurement from
every all-failure model in the comparison.
\end{abstract}
\maketitle

\noindent
\textbf{Equal winding numbers, different spacings.}
Call $m$ a twin-prime centre if $m-1$ and $m+1$ are both prime.
Consider two windows, each containing sixteen possible centres.
In each window the curve of Section~\ref{wind} winds fourteen times
clockwise about the origin.
\smallskip
\begin{center}
\small
\setlength{\tabcolsep}{9pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
Window for $m$ & Twin-prime pairs & Centres & Spacing & Winding\\
\midrule
$(16,32]$ & $(17,19),\ (29,31)$ & $18,30$ & $12$ & $-14$\\
$(97,113]$ & $(101,103),\ (107,109)$ & $102,108$ & $6$ & $-14$\\
\bottomrule
\end{tabular}
\end{center}
\smallskip
\noindent
With counterclockwise turns positive, each site other than a twin-prime
centre contributes $-1$ to the winding number. Each centre contributes
zero. The winding number therefore gives the count $16-14=2$ in both
windows. The spacing between the two centres changes from $12$ to $6$.

Section~\ref{circles} recovers the positions from weighted integrals
over two circles off the real axis. The first pair of centres lies
symmetrically about $24$, the second about $105$. Shifting the reference
point a quarter unit to the right gives distinct distances in each
window, $6.25$ and $5.75$ in the first, $3.25$ and $2.75$ in the second.
These distances determine disjoint intervals for the eigenvalues.

\smallskip
\noindent
\textbf{Guide to the examples.}
Sections 1--2 use finite words. Sections 3--6 examine extensions of
integer labels. Section 7 introduces the equation for four monodromy
examples. Sections 11--12 use comparison weights. Sections 13--14
treat twin primes. Section 15 and the appendix concern endpoints
twenty-four units apart.

\section{A negative intersection among six chains}\label{chains}
A saturated chain from $1$ to $19^2 31^2=346921$ in the divisor lattice
multiplies at each step by $A=19$ or $B=31$. Its word permutes $AABB$.
For a set $E$ of words let $B_E$ count its words by \emph{last} letter
(row) and \emph{first} letter (column). Write $H$ for the unrestricted
matrix. Here
\[
 H=\begin{pmatrix}1&2\\2&1\end{pmatrix},\qquad
 H^{-1}=\frac13\begin{pmatrix}-1&2\\2&-1\end{pmatrix}.
\]
The normalized trace $\nu(E)=\tr(H^{-1}B_E)/2$ is additive and
has total mass one. Fixing the first letter to be $A$ keeps one
column of $H$, and fixing the last letter to be $A$ keeps one row.
Each event has weight $1/2$. The intersection contains just $ABBA$,
so its weight is $-1/6$. Thus the inverse in the trace changes even
the sign of an individual contribution. For related divisor lattices and their commutator ranks see
\cite{h13,h20}. Here we retain the two ends of the word.

\section{Two labelled layers with the length suppressed}\label{layers}
Use $w\ge1$ distinct letters with positive multiplicities $\alpha_i$ and
total length $r\ge3$. At height $s$ group the words by their prefix
count vector $\gamma$, and put
\[
 C_\gamma=H^{-1} B_{\{\text{prefix counts }=\gamma\}},\qquad
 \mu_\gamma=\tr C_\gamma .
\]
The normalization now gives total mass $w$. The labels are the vectors
themselves, with letter identities fixed. Even a label of trace zero
can be retained.

\begin{prop}
Given $w$ and two such labelled trace tables at known heights
$s,s+1$ with $1\le s\le r-2$, one can recover $r$ and all
$\alpha_i$ if $w\ge3$, or if $w=2$ and both counts exceed one.
For one letter and for counts $(r-1,1)$ even the full matrices
at common internal heights can be independent of $r$.
\end{prop}
\begin{proof}
For $N=r!/\prod\alpha_i!$ and $D=\diag(\alpha_i)$, counting the ends gives
\[
 H=\frac{N}{r(r-1)}(\alpha\alpha^t-D),\qquad
 H^{-1}=\frac{r(r-1)}N\left(\frac{\mathbf1\mathbf1^t}{r-1}-D^{-1}\right).
\]
Define $M_i(s)=\sum_\gamma\mu_\gamma\gamma_i$ and
$L_i(s)=\sum_\gamma\mu_\gamma\binom{\gamma_i}{2}$.
Each end contributes one to the weighted number of letters $i$.
The internal places are exchangeable since each word's weight
depends only on its ends. Hence
\[
 M_i(s)=1+(s-1)\frac{w\alpha_i-2}{r-2},\qquad
 L_i(s)=\ell A_i+\binom{\ell}{2}D_i,\quad \ell=s-1,
\]
where $A_i$ weights an initial and an internal occurrence, and $D_i$
two distinct internal places. If only one internal place exists set
$D_i=0$. The two ends both equal $i$ with total weight
$(\alpha_i-1)(\alpha_i-r+1)/(r-1)$. Subtract this from
$\alpha_i-1$ and divide by $r-2$ to get
\[
 A_i=\frac{(\alpha_i-1)(2r-2-\alpha_i)}{(r-1)(r-2)}
    =L_i(s)-\frac{\ell-1}{\ell+1}L_i(s+1).
\]
Set $a_i=(M_i(s+1)-M_i(s))/w$, $b=2/w$ and $v=r-2$. Then
\[
 \alpha_i=a_iv+b,\qquad
 A_i=\left(a_i+\frac{b-1}v\right)
     \left(2-a_i-\frac{b-a_i}{v+1}\right).
\]
For $w\ge3$ choose a smallest $a_i$. It is at most $1/w<b<1$.
On the admissible values of $v$ the first factor is nonnegative and
strictly increasing, the second positive and strictly increasing.
For $w=2$ and both counts greater than one, $0<a_i<1=b$,
so the first factor is positive and constant and the second increases.
This proves uniqueness. For one letter $C_\gamma=1$. With counts
$(r-1,1)$ the two matrices at height $s$ are
\[
 C_{(s,0)}=\begin{pmatrix}1&0\\1-s&0\end{pmatrix},
 \qquad C_{(s-1,1)}=I-C_{(s,0)} .
\]
Indeed the first prefix permits $r-s-1$ internal positions for the
rare letter and one terminal position. This proves the exceptions.
\end{proof}

The input omits the length and the absolute labels of the remaining
integers in a chain. Either can identify information suppressed in
this experiment.

\section{Two tests on the same denominator}\label{rat}
The integer condition $n\equiv1\pmod {840}$ admits two useful
extensions. They give opposite answers twice on denominator $11$.
For a reduced positive fraction $x=n/q$ put
\[
 J(x)=nq,\qquad
 (F\star G)(x)=\sum_{a\mid n,\ b\mid q}
       F(a/b)\,G\big((n/a)/(q/b)\big).
\]
This convolution uses decompositions without cancellation.
Let $*$ denote ordinary Dirichlet convolution.

\begin{prop}
Among complex-linear extensions of all arithmetic functions which
agree with them on the integers, are invariant under $x\mapsto1/x$,
preserve pointwise products and carry $*$ to $\star$, the only one is
$Ef(x)=f(J(x))$.
\end{prop}
\begin{proof}
Since $(n,q)=1$, the products $ab$ in the sum run once over the
divisors of $nq$. This verifies existence. For uniqueness consider
the point indicators $\delta_j$. Each $E\delta_j$ takes values in
$\{0,1\}$ by idempotence. In
\[
 E\delta_{nq}(x)=(E\delta_n\star E\delta_q)(x)
\]
the summand $a=n$, $b=1$ equals one by inversion symmetry.
All others are nonnegative, so the left side is one. Apply $E$
to the pointwise identity $f\delta_{nq}=f(nq)\delta_{nq}$ at $x$.
\end{proof}

For a unit denominator modulo $M$, this extension tests $nq\equiv1$,
whereas reduction in the localized ring tests $n\equiv q$.
They agree on the entire layer of reduced fractions with denominator
$q$ exactly when $q^2\equiv1\pmod M$. Indeed the two permissible
classes are $q^{-1}$ and $q$. Either is attained by requiring
$n\equiv1\pmod q$ as well. At $M=840$ one obtains
\[
\begin{array}{crrcc}
\toprule
x& nq\bmod 840 &(n-q)\bmod840 &J\text{ test}&\text{reduction}\\
\midrule
851/11&121&0&0&1\\
2291/11&1&600&1&0\\
2549/29&1&0&1&1\\
\bottomrule
\end{array}
\]
The last agreement persists on the whole layer since $29^2=841$.
For a nonunit denominator the first test always fails, and ring
reduction of the fraction is undefined.

\section{Two separately completed lines}\label{sign}
For $x\in\R^n$ and a positive integer $d$ let $\iota_{n,d}(x)$ list the signs of all
polynomials over $\Q$ in $n$ variables of total degree at most $d$.
Let $X_{n,d}$ be the closure of these lists in the product of the
discrete spaces $\{-,0,+\}$. The familiar three positions at a real
algebraic root in the constructible picture of the real spectrum
\cite{coste} have an elementary finite-degree analogue. Rational
cuts specify a location on the extended line. At a finite real
root of degree at most $d$ its minimal polynomial changes sign.
The left limit, the point and the right limit give three distinct
lists. Every polynomial in the list has constant sign on some
punctured interval on each side, so these exhaust the possibilities.
At any other finite location there is just one list.

\begin{prop}
Neither addition nor multiplication on true points extends
continuously from $X_{1,1}\times X_{1,1}$ to $X_{1,1}$. On joint
data the sum extends from $X_{2,d}$ and the product from $X_{2,2d}$
to $X_{1,d}$.
\end{prop}
\begin{proof}
Hold $-\sqrt2$ fixed and approach $\sqrt2$ from above. The
inputs converge to the pair of true points and the sums remain
positive, missing the isolated true point $0$. For multiplication
hold $\sqrt2$ fixed instead. The products miss the isolated true
point $2$. On joint data each requested output coordinate is
already a coordinate, given by $P(X+Y)$ or $P(XY)$. Its degree
is bounded by $d$ or $2d$. The resulting continuous map takes
values in the required closure by density.
\end{proof}

\section{A count that depends on the generator}\label{generator}
Fix a transcendental $x$ and identify $\Q(x)$ with $\Q(T)$ via
$T\mapsto x$. For a nonzero rational function $R$ set
\[
 \tau_x(R(x))=\prod_{\pi}(1+|v_\pi(R)|).
\]
The primes of $\Z[T]$ here include the ordinary primes as well as
the primitive irreducible polynomials, taken up to associates.
For example $\tau_x(1+x)=2$ and $\tau_x(1+1/x)=4$,
although $x$ and $1/x$ generate the same field.

\begin{prop}
A nonconstant $f\in\Q(T)$ preserves this count under $R\mapsto R(f)$
for every nonzero $R$ precisely when $f=\pm T+b$ with $b\in\Z$.
\end{prop}
\begin{proof}
Write $f=A/B$ in lowest terms. If $B$ is nonconstant, take an
integer $n$ for which $A-nB$ is nonconstant. Its coprimality to $B$
gives at least two nonconstant primes in $f-n$, although $T-n$ has
count two. Thus $f$ is a polynomial. Write $f(0)=p/q$ in lowest
terms. The polynomial $qf-p$ has a root at zero and must have
count two, since $qT-p$ is primitive linear. Therefore its degree
is one. Write $f=(aT+b)/c$ with $c>0$ and $\gcd(a,b,c)=1$.
The content of $aT+b$ divided by $c$ must be one, since $f$
itself has count two. Hence $c=1$. Taking $R=T-b$ forces
$|a|=1$. Conversely the indicated substitutions are automorphisms
of $\Z[T]$ and permute the prime classes.
\end{proof}

\section{Locating a point after erasing polynomial names}\label{radial}
For $d\ge1$, $\sigma>d$ and $x\in\R$, consider the locally finite
measure
\[
 \Lambda_x=\sum_{0\ne P\in\Z[T],\,\deg P\le d}
       H(P)^{-\sigma}\delta_{|P(x)|},\qquad
 H(P)=\max_j|[T^j]P|.
\]
To see local finiteness, fix the nonconstant coefficients. Only
$O_R(1)$ choices of the constant put $|P(x)|\le R$. A dyadic
height block $[H,2H)$ therefore costs $O_R(H^{d-\sigma})$.
One way to measure the distribution is to trace the ellipses
\[
 841+\ii P(x)+\tfrac14\cos\theta+\ii t\sin\theta,\qquad t>0 .
\]
They have winding one about $841$ exactly for $t>|P(x)|$, with
contact interpreted by the lower limit. Averaging from $0$ to $r$
and multiplying by $r$ gives, after weighting, the integral of
$(r-u)_+$ against $\Lambda_x$. Its second distributional derivative
after extension by zero to $r\le0$ recovers even the atom at zero.

\begin{prop}
A zero atom occurs exactly at real algebraic numbers of degree at most
$d$. A positive gap above zero occurs exactly at rationals $p/q$ in
lowest terms, and the first positive location is then $q^{-d}$.
For $d=1$ the ordered pair $(\Lambda_x,\Lambda_{x+2})$ determines $x$.
\end{prop}
\begin{proof}
The first claim follows from the definition. At $p/q$ every value
is a multiple of $q^{-d}$, attained by $(aT+b)^d$ with
$ap+bq=1$. At an irrational point the pigeonhole principle gives
nonzero linear values arbitrarily near zero.

For $d=1$ and $x$ irrational, equal absolute values imply equality
of the two coefficient pairs up to sign. Thus atoms of mass exactly
two have height one. The farthest occurs at $1+|x|$. Recover
$|x+2|$ in the same way and subtract the squares. At a rational
point the gap gives $q$, and the zero mass is
$2\zeta(\sigma)\max(|p|,q)^{-\sigma}$ by summing the multiples
of $qT-p$. We thus know
$U=\max(|p|,q)$ and $V=\max(|p+2q|,q)$. If $U=q$, then
$p=V-2q$. If $U>q$, then $p=U$ exactly for $V=U+2q$ and
$p=-U$ otherwise.
\end{proof}
A single measurement always has the symmetry $x\mapsto-x$, by
substitution of $-T$. The recovery uses the complete measures,
including their atom masses.

\clearpage
\section{One reflection versus finitely many translates}\label{reflect}
Let $\beta(n)$ be the number of ordered pairs $d,j\ge2$ with
$dj=|n|$, with value zero at $0$. Thus
$\beta(n)=\tau(|n|)-2$ for $|n|\ge2$. The paired series
and the residue-class selector are
\[
 B(z)=\sum_{n\ge2}\beta(n)\left(\frac1{z-n}+\frac1{z+n}\right),
 \qquad A(z)=\frac{\pi}{840}\cot\frac{\pi(z-1)}{840}.
\]
The paired terms on compact sets away from the poles are eventually
$O(\beta(n)/n^2)$, a summable bound. For $h$ a positive integer write
$B_\pm=B(z\pm h)$ and $\lambda=2\pi\ii$. We use the integer
connection with general shift $h$, extending the case $h=1$
in \cite[Eq.~(6.1)]{h39},
\begin{equation}\label{system}
 \lambda Y'=C_hY,\qquad C_h=
 \begin{pmatrix}0&A&0\\0&-B_-&B\\0&0&-B_--B_+\end{pmatrix}
 \quad\text{on }\C\setminus\Z.
\end{equation}
Take one solution with $Y_3\ne0$. Choose a germ of $R=Y_2/Y_3$
at each observation point by continuation along a fixed path.

\begin{prop}
For $U(z)=R(-z-h)$ one has the meromorphic identity
\[
 B(z)=\lambda\,\frac{R'-RU'}{1-RU}.
\]
The function $B(z)$ and the germs $R(z+c)$ for any finite set of
distinct constants $c$ are jointly differentially algebraically
independent over $\C(z)$, even after adjoining differentially algebraic
germs to the base.
\end{prop}
\begin{proof}
Oddness gives $\lambda R'=B+RB_+$ and
$\lambda U'=B_++UB$. If $RU\equiv1$, these equations give
$U'=R'/R=-R'/R^2$, so $R$ is constant. This would make $B$
and its translate proportional. Regularity at zero would then
propagate to every positive multiple of $h$, including a composite
integer. Solving the two equations proves the formula.

For the obstruction use \cite[Theorem 1.1]{h5}, specifically the
differential independence of the distinct translates of $B$.
Join $c$ to $c+h$ for every observed $c$ and include vertex zero.
The components are finite paths, possibly singletons. In each
choose one translate of $B$, taking $B(z)$ in the component of zero.
Together with the edge ratios these generate every vertex function
by the edge equations. Division is legitimate since no ratio is
identically zero. There are exactly as many generators as vertices.
Their differential transcendence degree is at least the number of
vertices by the cited result, proving the assertion.
\end{proof}

When $h$ is odd, the fixed point $z_*=-h/2$ is ordinary. For a single
branch and $u=R(z_*)$ the answer at that point is
\[
 B(z_*)=\begin{cases}
 \lambda R'(z_*)/(1-u),&u\ne1,\\
 -\lambda R'''(z_*)/R''(z_*),&u=1 .
 \end{cases}
\]
In local coordinate $x$ the equation reads
$\lambda R'=b(x)-R b(-x)$ with $b(x)=B(z_*+x)$.
When $u=1$ its first three derivatives of the solution obey
$R'=0$, $\lambda R''=2B'(z_*)$ and
$\lambda R'''=-R''B(z_*)$. Every nonzero weight contributes
negatively to $B'(z_*)$. The statement concerns exact germs.
Observing a further branch or individual solution components changes
the input.

\section{A third-order pole and a simple pole at the same point}\label{scale}
In \eqref{system} use $h=4$ and variable $w$. Multiply the entire
right hand side by $s$ in this fixed frame, and denote by $H(s)$ the
transport on one based positive circuit of $10$ with a returning stem.
The path series is entire in $s$ by its factorial bound on compact
parameter sets. The three weights at $6,10,14$ all equal two, so
the diagonal is $(1,\ee^{-2s},\ee^{-4s})$.

\begin{prop}
The two matrix functions
\[
 (I-\ee^{-2\ii z}H(\ii z))^{-1},
 \qquad (I-\ee^{-2\ii z}\exp(\ii z\log H(1)))^{-1}
\]
have poles at $z=\pi$ of orders three and one, respectively. Here
$\log$ denotes the principal matrix logarithm.
\end{prop}
\begin{proof}
The determinant of the first denominator has a triple zero there.
To find its rank, put $\xi=w-10$ and
$B(c+\xi)=2/\xi+b_c+O(\xi)$ for $c=6,10,14$.
At $s=\ii\pi$ the differential coefficient is $C_4/2$.
Use diagonal solutions $1,u,v$ normalized by
\[
 u=\xi^{-1}\exp(-b_6\xi/2+O(\xi^2)),\quad
 v/u=\xi^{-1}\exp(-b_{14}\xi/2+O(\xi^2)).
\]
They are single-valued near the puncture. After their removal the
two adjacent coefficients are $Au/2$ and $Bv/(2u)$, with residues
$A(10)/2\ne0$ and $(b_{10}-b_{14})/2$. The latter is nonzero since
\[
 b_c^{(L)}=\frac{\beta(c)}{2c}
       +\sum_{\substack{2\le n\le L\\n\ne c}}
         \frac{2c\beta(n)}{c^2-n^2},\qquad
 b_{10}^{(20)}-b_{14}^{(20)}
       =\frac{65357033717}{194090796900}>0 .
\]
For $n>20$ the summand decreases with $c$ on $[10,14]$ whenever
its weight is positive. Both adjacent entries of the local unipotent
return are nonzero by integration. Consequently the first denominator
has rank two at $\pi$, even after transport back along the stem.
Its adjugate is nonzero there. For the second denominator one fixed
basis diagonalizes $H(1)$, whose three eigenvalues are distinct
positive numbers. All three scalar denominators have simple zeros.
\end{proof}
A change of frame depending on $w$ introduces a derivative term.
Scaling after such a change can alter this experiment.

\section{All positive words and one lost word}\label{word}
Use matrix product order for words and write $[g,f]=gfg^{-1}f^{-1}$.
A positive simple circuit based by a stem at $m$ has diagonal
$(1,\ee^{-a},\ee^{-a-c})$ where $a=\beta(m-h)$, $c=\beta(m+h)$.
Put $s_g=a+c$ for its matrix $g$.

\begin{prop}
Two such matrices $g,f$ distinguish all positive words exactly when
$gf\ne fg$ and $s_g+s_f>0$.
\end{prop}
\begin{proof}
Commuting letters fail the test. If $s_g=s_f=0$, both are
unitriangular of size three, so $gf$ and $fg$ differ by a central
element and $gffg=fggf$.

Each adjacent two-by-two quotient acts by affine maps of slopes
$\ee^a$ or $\ee^c$. In a noncommuting quotient translate a fixed
point of a map of slope different from one to zero. The other
translation is nonzero. After scaling, the maps have the form
$G(x)=\ee^A x+1$, $F(x)=\ee^B x$, with $A,B$ nonnegative
integers and $B>0$. If $n_j$ counts the $F$'s before the $j$th
$G$, the translation of a word with $k$ copies of $G$ is
\[
                 \sum_{j=1}^k \ee^{A(j-1)+Bn_j}.
\]
Transcendence of $\ee$ \cite{hermite} determines the exponents with
multiplicity. They are already in increasing order with ties allowed,
so they determine every $n_j$. The slope gives the total number of
$F$'s, including any final ones.

If both adjacent quotients commute, at least one has a slope different
from one. Move its common fixed point to zero by an upper triangular
conjugation. The corresponding adjacent entry now vanishes for both
letters. This kills the cross term in position $13$ in every product,
so the $13$ block gives an affine action of slopes $\ee^{s_g},\ee^{s_f}$.
It must be noncommuting, since the other entries already commute.
The same argument applies.
\end{proof}

Take $h=12$, $m=8401,15961$, with disjoint simple access arcs
apart from the base point. Their triples of left, central and right
weights are $(0,2,2)$ and $(2,2,0)$. In the first adjacent quotient
$g$ is a nonzero translation because $A$ has residue one and the
left kernel is regular. The slope of $f$ is $\ee^2$. In particular
the two matrices satisfy the positive-word criterion.

Let $C=[g,f]$, $W=[g,[f,C]]$. The image of $C$ is unitriangular.
Conjugation scales its two adjacent entries by $(1,\ee^2)$ for $g$
and $(\ee^2,1)$ for $f$. Thus $W$ has only a possible off-diagonal
entry in position $13$. Conjugation by $gf^{-1}$ fixes that entry,
so $[gf^{-1},W]$ has identity transport. It is a nontrivial loop.
Fill in every other puncture and read the resulting free word by
unit steps right and up for $g,f$. For a closed grid path record the
winding in each square with lower left vertex $(i,j)$ as the coefficient
of $X^iY^j$ \cite{barmak}. Concatenation adds these polynomials,
conjugation translates the squares, and $C$ has polynomial one.
The lost word has polynomial
\[
              (XY^{-1}-1)(X-1)(Y-1)\ne0 .
\]
A cancellation of inverse letters leaves every winding unchanged.
This example uses the original triangular representation. Faithful
representations on Gaussian punctures use different matrices
\cite{h29,h31}.

\section{Four loops in a common basis}\label{phase}
Keep $h=12$ and change only the $23$ entry of \eqref{system} to
$B_t$, replacing $\beta(n)$ in the paired sum by
\[
 b_t(n)=\sum_{\substack{dj=n\\d,j\ge2}}
             \exp\big(\ii t\log(d/j)\big),\qquad n\ge2 .
\]
The coefficients are even in $t$. On $|\Im t|\le\delta<1$ the
summable majorant for the tail is a constant times
$\sum_{d,j\ge2}(dj)^{-2+\delta}$. Fix all stems and the base point
independently of the real parameter.

\begin{prop}
Every based loop has the same characteristic polynomial for every $t$.
Outside one countable exceptional set, any two parameter values give
similar matrices for each loop separately. Simultaneous similarity
on the four marked loops in the table is equivalent to equality of
the absolute parameters.
\end{prop}

\begin{center}
\begin{tabular}{rrrr}
\toprule
$m$& product at $m$&$m-12$&$m+12$\\ \midrule
841&$29^2$&829&853\\
10081&$17\cdot593$&10069&10093\\
38641&$17\cdot2273$&38629&38653\\
70561&$41\cdot1721$&70549&70573\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
The diagonal transport is independent of $t$. For each loop,
fixed eigenvalue $\eta$ and $j=1,2,3$, a maximal nonzero minor of
$(T(t)-\eta I)^j$ is holomorphic on the strip by the path series.
Except at isolated zeros the rank is maximal. Identically zero
matrices need no exceptional set. The fundamental group is countable
by exhaustion by punctured discs. Taking the union proves the first
two claims.

All eight endpoints in the table are prime, as are the displayed
factors. Put $f_\pm=\exp(-\lambda^{-1}\int B_\pm\dd z)$
with integral from the common base along the chosen stem. These
functions are regular and nonzero near the given centre. Removing
$\diag(1,f_-,f_-f_+)$ leaves adjacent upper coefficients
$Af_-/\lambda$ and $B_t f_+/\lambda$. The adjacent integrals
on the stem and its reverse cancel, giving
\[
 Q_m(t)=(T_m(t)-I)^2=f_-(m)f_+(m)b_t(m)E_{13}.
\]
In particular $Q_{841}$ never vanishes. The scalar $q_m(t)$ in
$Q_m(t)=q_m(t)Q_{841}(t)$ is invariant under a common basis change.
Dividing by $q_m(0)$ removes the fixed stem factors. The three
resulting numbers are $\cos(\omega_jt)$ with
\[
 \omega_1=\log(593/17),\quad
 \omega_2=\log(2273/17),\quad \omega_3=\log(1721/41).
\]
If these agree at $s,t$, then
$\omega_j(s-\epsilon_jt)\in2\pi\Z$ for signs $\epsilon_j$.
Two signs coincide, and their frequency ratio is irrational by
the distinct numerator primes. Thus $s=\pm t$. Conversely evenness
gives identical equations for those two parameters.
\end{proof}

The choice of four loops proves sufficiency. The two ratios with
frequencies $\omega_1,\omega_2$ agree at
$\pi/\omega_1+\pi/\omega_2$ and $\pi/\omega_1-\pi/\omega_2$.
This particular ambiguity gives no minimality statement about full
matrices. A signed complex parameter in the Gaussian problem
\cite{h45} uses a different phase convention.

\section{Equal returns on every concentric circle}\label{period}
Here is a comparison model for \eqref{system}. For an even
$48$-periodic weight $b$ replace all copies of $B$ by
\[
 B_b(z)=\frac{b(0)}z+\sum_{n\ge1}b(n)
             \left(\frac1{z-n}+\frac1{z+n}\right).
\]
Use $h=12$ and keep $A$. Take $b_1,b_2$ equal to one except for their
respective zero classes
\[
       \{\pm5,\pm7\},\qquad \{\pm19,\pm7\}\pmod {48}.
\]
The first sequence has pairs of zeros two apart at centres
$\pm6\bmod48$. The second has none.

Nevertheless the two return matrices are similar on each positively
oriented circle about zero of nonintegral radius. Indeed $d=b_1-b_2$
is even and $d(n+24)=-d(n)$. Thus $d(n-12)+d(n+12)=0$.
On $-N\le n\le N$ the two sums also agree by evenness, so each
vanishes. For $N$ the integer part of the radius the common sum
$s=\sum_{-N\le n\le N} b_j(n-12)$ is at least one by its central
term. The three eigenvalues $1,\ee^{-s},\ee^{-2s}$ agree and
are distinct. The basis may depend on the radius. The periodic
weights are artificial, and conclusions about the arithmetic
weights below require their own proofs.

\section{Deleting a single frequency}\label{deleted}
For an integer $L\ge3$ the series
\[
             D_L(s)=(\zeta(s)-1-L^{-s})^2,\qquad s>1,
\]
has nonnegative integer Dirichlet coefficients. Its positive square
root has coefficient one at each integer $n\ge2$ except $L$.
Write $c(d)$ for that coefficient at an allowed distance $d>1$,
taking missing frequencies to have value zero. On finite subsets of
the line with pairwise distances greater than one put $1$ on the
diagonal and $c(|x-y|)$ elsewhere.

Every two-point test is positive semidefinite. Every test of any size
whose distances all exceed $L$ is positive semidefinite as well,
since the matrix is then the indicator of equality modulo $\Z$,
a direct sum of all-ones blocks after permutation. Yet at $0,2,L+2$
the determinant is
\[
 \det\begin{pmatrix}1&1&1\\1&1&0\\1&0&1\end{pmatrix}=-1 .
\]
The same defect persists at $0,x,x+L$ for every integer $x>L$.
The diameter can go to infinity with a single fixed edge. The
deletion takes place in the square root, before convolution.

\section{One fewer turn for a twin pair}\label{wind}
Return to the original $\beta$ and put
\[
 D(z)=B(z-1)+B(z+1),\qquad S_n=\beta(n-1)+\beta(n+1).
\]
For $n\ge13$, $S_n=0$ precisely when $n-1,n+1$ are prime.
Here is a fixed-window construction with explicit constant heights.
For integers $X\ge13$, $1\le l\le X$, set $R=X+l$,
$\eps=10^{-5}(R+1)^{-1/4}$ and $a=2\eps$, $b=\eps$.
Put $A_0=a^2$, $B_0=b^2$ and $P_y=-y\Im D(x+\ii y)$. Form
\[
\begin{aligned}
 G&=\frac{A_0 P_b-B_0 P_a}{A_0-B_0},&
 H&=\frac{A_0B_0(P_a-P_b)}{A_0-B_0},\\
 T&=\frac{A_0B_0}{A_0-B_0}\Re\big(D(x+\ii b)-D(x+\ii a)\big),&
 \Sigma&=\frac{T}{\sqrt{GH}} .
\end{aligned}
\]
Traverse $\Gamma(x)=\Sigma+\ii(G-3/256)$ from $X+1/2$ to
$R+1/2$ and close by a straight segment.

\begin{prop}
The closed curve stays at distance at least $1/256$ from zero.
With counterclockwise winding positive,
\[
 l+\wind(\Gamma,0)=
     \#\{X<m\le R\mid m-1,\ m+1\ \text{are prime}\}.
\]
\end{prop}
\begin{proof}
Let $d_n=x-n$ and
$W(d)=A_0B_0/((d^2+A_0)(d^2+B_0))$.
Taking differences of the paired fractions gives the absolutely
convergent identity
\[
           (G,T,H)=\sum_{n\in\Z} S_n W(d_n)(1,d_n,d_n^2).
\]
In particular $G,H>0$. If $|x-m|\le1/2$, the contribution with
$n\ne m$ to each coordinate is bounded in absolute value by
\[
 E=3072\eps^4\sqrt{R+1}<10^{-6}\eps^2 .
\]
Indeed for $n=m+j$, $j\ne0$, one has $|d_n|\ge |j|/2$,
$S_n\le 8\sqrt{R+1}\sqrt{|j|}$ and
$W(d_n)\le4\eps^4/|d_n|^4$. Sum using
$\sum_{j\ge1}j^{-3/2}\le3$. At a half-integer the central
contribution to $G$ is at most $256\eps^4\sqrt{R+1}$.
Thus every cell starts and ends below $G=1/128$.

In the band $1/128\le G\le1/64$ the central term $G_m$ is
at least $1/256$. Also $|d_m|>\eps$, since $W(\eps)=2/5$
and $S_m$ is a positive integer there. In the three coordinates
the error relative to the respective central term is at most
$256\cdot10^{-6}$. Consequently $\Sigma$ has the sign of $d_m$
and $|\Sigma|>0.99$. Outside that band the imaginary part has
absolute value at least $1/256$, including on the closing segment.

A cell with $S_m=0$ stays below the band. For $S_m>0$ the centre
has $G\ge1$. On the way to the centre all crossings in the band
are on the left, and on the way out all are on the right. The net
crossing of the positive real ray is one downward crossing.
Formally one may choose a regular level inside the band by a small
vertical displacement, which preserves the winding by the distance
bound. This gives one clockwise turn per occupied cell.
\end{proof}

For $(18,24]$ and $(24,30]$ the windings are $-6$ and $-5$.
The second window contains the centre $30$ of $(29,31)$.
The margin controls perturbations of the normalized curve. Small
raw errors in $D$ need not stay small after forming the quotient.
Other ways of encoding the same arithmetic pairs appear in
\cite{h6,h26}.

\section{Locating a pair from two circles off the real axis}\label{circles}
Fix an integer $20\le a\le10^{23}$, put $u=a+1/4$ and
$t(z)=(z-u)/8$. On the two positive circles $|z-u\mp8\ii|=2$
both $D$ of Section~\ref{wind} and $C(z)=\pi\cot(\pi z)$ are
holomorphic inside. Their unweighted integrals vanish. For
$0\le k\le130$ take the sum over the two circles
\[
 h_k(F)=-\frac1{2\pi\ii}\sum_{\pm}\oint
    \frac{t(z)^k F(z)}{(1+t(z)^2)^{144}}\dd z,\qquad F=C,D .
\]
With $t_p=(p-1/4)/8$ this equals
$\sum_{p\in\Z}b_{a+p}t_p^k/(1+t_p^2)^{144}$, where $b_n=1$
for $C$ and $b_n=S_n$ for $D$. Indeed for each real-pole
fraction the residues at the auxiliary poles sum to the negative of
the real residue, since the residue at infinity vanishes. The paired
series converge uniformly on the circles, and the resulting moments
converge absolutely.

For $0\le i,j\le64$, $k=i+j$, form the real symmetric matrices
\[
 U_{ij}=64\big(2h_k(D)+2h_{k+2}(D)+h_{k+2}(C)\big),
 \qquad V_{ij}=h_k(C).
\]
\begin{prop}
The eigenvalues of $Uq=\lambda Vq$ below $64$ correspond one-to-one
to the twin centres $m=a+p$, $-7\le p\le8$, with
\[
             (p-1/4)^2\le\lambda<(p-1/4)^2+1/8 .
\]
In particular each such eigenvalue determines the side of $u$.
\end{prop}
\begin{proof}
In polynomial coordinates the denominator is
$\sum_p w_p |P(t_p)|^2$ for $\deg P\le64$, $w_p=(1+t_p^2)^{-144}$.
The numerator inserts a factor
\[
 \mu_p=(p-1/4)^2+2 S_{a+p}\big((p-1/4)^2+64\big).
\]
Both forms are positive definite. Precisely the claimed sites have
$\mu_p<64$. In increasing order, the $j$th eigenvalue is at least
the $j$th smallest $\mu_p$, since any $j$-space contains a nonzero
polynomial vanishing at the first $j-1$ sites.

For the upper estimate interpolate at $t_p$ for $-32\le p\le32$.
Let $L_l$ be the cardinal polynomial at $t_l$, $-7\le l\le8$.
For $|p|>32$, pairing the opposite factors gives
\[
 |L_l(t_p)|\le
 \frac{|p|^{65}}{|p-l|(32+l)!(32-l)!}
 \le 2(\ee |p|/32)^{64}.
\]
Use the first $j$ low sites with interpolants $w_l^{-1/2}L_l$.
These give orthonormal coordinate vectors on the interpolation
grid. Each contributes to the numerator outside the grid at most
\[
 \sum_{|p|>32}K(1+2S_{a+p})(32/|p|)^{158},\qquad
 K=256\cdot2^{144}3^{128}(8.1/32)^{286}<10^{-63}.
\]
Indeed $w_l^{-1}\le2^{144}$,
$\mu_p\le64(1+2S_{a+p})(1+t_p^2)$ and
$|t_p|\ge |p|/8.1$. Since
$1+2S_{a+p}\le 4\cdot10^{12}(|p|/32)^{1/2}$ on this tail,
the sum is below $10^{-49}$ by integral comparison.
Cauchy--Schwarz bounds the tail for a unit coefficient vector
by the sum of at most sixteen such contributions. The denominator
is at least one. The min--max principle now gives the upper bound,
since $(8-1/4)^2+1/8<64$. Distinct candidate squares differ by
at least $1/2$, as seen by subtraction.
\end{proof}

For the two opening windows take $a=24$ and $a=105$, respectively.
At $a=24$ the two low eigenvalues identify $30$ and $18$ in that order,
with interval lower endpoints $529/16$ and $625/16$. At $a=105$ they
identify $108$ and $102$, with lower endpoints $121/16$ and $169/16$.
Each interval has width $1/8$. Without the quarter shift the two
squared distances in each window would tie. This exact moment statement
does not assert good conditioning of the monomial basis.

\section{Four heights that separate a finite window}\label{four}
This comparison concerns the centres $m_k=840k+1$,
$6\le k\le10$, with endpoints $m_k\pm12$. Call a row a hit if
its centre is composite and both endpoints are prime. Put
$K_v(x)=v/(x^2+v^2)$ for $v>0$. For a fixed row $m=m_k$ define
\[
\begin{aligned}
 P_v(x)&=\sum_{j\in840\Z}K_v(x-j),\\
 Q_v(x)&=\sum_{j\in\Z}\beta(m+j)K_v(x-j),\\
 S_v(x)&=\sum_{j\in\Z}\big(\beta(m+j-12)+\beta(m+j+12)\big)K_v(x-j),\\
 J_k(v)&=\frac1\pi\int_{-420}^{420}
       \frac{P_vQ_v}{(P_v+Q_v)(1+S_v)}\dd x .
\end{aligned}
\]
Here $S_v$ names a field local to this section. These are the
negative imaginary parts of the three coefficients $A,B,B_-+B_+$
at $m+x+\ii v$, before the indicated scalar combination. Let
\[
 y=\frac3{2^{22}},\qquad
 \mathcal C=\{1,4,16,64\},\qquad
 I_c=\sum_{k=6}^{10}\frac{56}{k(k+1)}J_k(cy).
\]
Call real coefficients $a_c$ admissible when
$\sum a_c=0$ and $\psi(x)=\sum a_c/(1+cx)\ge0$ for $x\ge0$.

\begin{prop}\label{foursep}
For every admissible vector supported on at most three of these
heights, $\sum a_c I_c\le0$. The admissible four-term expression
\[
                  L=3I_1-7I_4+7I_{16}-3I_{64}
\]
is at least $0.00019591328$. If every row failed, it would be
less than $0.000021$. Thus the four measurements certify a hit.
\end{prop}

\begin{proof}
Put $D_4(x)=\prod_{c\in\mathcal C}(1+cx)$. Partial fractions give
\[
 \frac{x^{j+1}}{D_4(x)}
   =\sum_{c\in\mathcal C}\frac{a_{jc}}{1+cx},
 \qquad a_{jc}=\frac{(-1)^{j+1}c^{2-j}}{\prod_{d\ne c}(c-d)},
 \qquad M_j=-\sum_c a_{jc}I_c\quad(0\le j\le2),
\]
where $d$ ranges over $\mathcal C$. The rational enclosures
proved in Appendix~\ref{cert} are
\[
\begin{array}{r@{\qquad}rr}
 \toprule
 c&\multicolumn{2}{c}{10^{11} I_c}\\
 &\text{lower}&\text{upper}\\\midrule
 1  & 66711742915 &66711794397\\
 4  & 66749982013 &66750128363\\
 16 & 66805683952 &66806209663\\
 64 & 66832800037 &66834842180\\
 \bottomrule
\end{array}
\]
Using these endpoints alone gives
$10^{13}(M_0,M_1,M_2)\ge(21707885,5945946,741867)$
coordinatewise. When $c_*$ is omitted, the numerator over $D_4$
is $x(\alpha+\delta x)(1+c_*x)$ by degree and vanishing at zero.
Nonnegativity gives $\alpha,\delta\ge0$. The corresponding combination
is $-\alpha M_0-(\delta+c_*\alpha)M_1-c_*\delta M_2\le0$.
For $L$ the numerator is $105x(1-8x)^2$. The same table gives
the stated lower bound.

It remains to justify interpreting this sign. On a failed row
write $(p_v,q_v,r_v)=(P_v,Q_v,S_v)/v$ and
$H_v=p_vq_v/(p_v+q_v)$. The zero subscripts denote pointwise limits
off the integers. Replace the actual integrand $F_v$ by
\[
 F_v^\circ=\frac{vH_0}{1+vr_0},\qquad
 J_k^\circ(v)=\frac1\pi\int_{-420}^{420}F_v^\circ\dd x .
\]
Lemma~\ref{freeze} below gives integrability and
$|J_k-J_k^\circ|\le4v^{3/2}$. On a failed row
\[
 \sum_c a_c F_{cy}^\circ=-\frac{H_0}{r_0}\psi(yr_0)\le0.
\]
Thus under universal failure
\[
 L\le\left(\sum_{k=6}^{10}\frac{56}{k(k+1)}\right)
       4y^{3/2}(3+7\cdot8+7\cdot64+3\cdot512)<0.000021 .
\]
This uses $64y\le2^{-14}$. The contradiction establishes existence.
\end{proof}

A subsequent direct check identifies $k=8$ with centre $6721=11\cdot611$
and endpoints $6709,6733$. Their distance is $24$. The proposition
compares zero-sum tests of the stated sign on these four heights.
It supplies neither a lower bound at distant windows nor a restriction
on other three-measurement procedures.

\appendix
\section{Two bounds for the four-height calculation}\label{cert}
We give the analytic error for the failure model first. The separate
error in computing the original integrals does not use that model.

\begin{lem}\label{freeze}
For a failed row of Section~\ref{four} and $0<v\le2^{-14}$ the
frozen integral exists and $|J_k(v)-J_k^\circ(v)|\le4v^{3/2}$.
\end{lem}
\begin{proof}
For any of $p,q,r$ one has $0\le1/p_v-1/p_0\le v^2$,
with the corresponding substitutions. Indeed differentiate
the reciprocal of $\sum b_j/((x-j)^2+u)$ in $u$. Its derivative
is at most one since each nonzero $b_j$ is an integer at least one.
Consequently $0\le1/H_v-1/H_0\le2v^2$. Changing numerator and
denominator separately and using the derivative of $t/(v+t)$
for $t=1/r_v$ gives
\begin{equation}\label{fdiff}
       -2v^3H_0^2\le F_v-F_v^\circ\le v^2 H_0 .
\end{equation}
Over the period $p_0\le4/x^2$ by the partial fractions of
$\csc^2$ and $|\sin t|\ge2|t|/\pi$ for $|t|\le\pi/2$.
On $|x|\ge1/2$ the integrated costs in \eqref{fdiff}, divided
by $\pi$, are bounded by $58v^3$ and $6v^2$.

Each single sequence $\beta(m+j+d)$, $d=0,\pm12$, is at most
$200+2\sqrt{|j|}$. Its sum against $j^{-2}$ over $j\ne0$ is
less than $1024$ by integral comparison. On $|x|\le1/2$
the corresponding noncentral sum is at most $4096$.
If $\beta(m)=0$, use $H_0\le\min(4/x^2,4096)$ there.
The integrals of this majorant and its square over $\R$ divided
by $\pi$ are $512/\pi$ and $128\cdot32^3/(3\pi)$.

Otherwise failure forces $\beta(m-12)+\beta(m+12)\ge1$.
On this central half-width write $d=x^2+v^2$ and
$\mathcal H(a,b)=ab/(a+b)$. The new expression is
\[
 F_v=\frac{v\mathcal H(dp_v,dq_v)}{d+vdr_v}.
\]
For $F_v^\circ$ replace $d$ by $x^2$ and the three subscripts
by zero. The normalized arguments $dp_v,dq_v,dr_v$ increase
from the frozen ones by at most $v^2$ times $1,4096,8192$,
respectively. This follows termwise from $|x-j|\ge|x|$ for
$j\ne0$ and an upper bound $v^2/(x-j)^2$ for the difference
of normalized kernels. For the gate, sum only over $840\Z$.
Both partial derivatives of $\mathcal H$ are at most one, its
frozen value is at most $x^2p_0\le2$ on this half-width by the
noncentral bound for the gate, and the frozen denominator is at
least $x^2+v$. This also proves integrability. Integrating the
positive and negative costs separately over the real line gives
\[
 \frac1\pi\int_{\R}\frac{4097v^3}{x^2+v}\dd x=4097v^{5/2},\qquad
 \frac1\pi\int_{\R}\frac{2v^3(1+8192v)}{(x^2+v)^2}\dd x
        \le2v^{3/2}.
\]
Combining the bounds, the positive cost is below
$180v^2+4097v^{5/2}$ and the negative below
$10^6v^3+2v^{3/2}$. Each is less than $4v^{3/2}$ in the stated range.
\end{proof}

\subsection*{Enclosures of the measured averages}
The companion file \texttt{four\_heights.py} uses integer arithmetic
and rational endpoints. We detail the bounds so that the table can
be checked independently of the implementation.

\emph{Spatial cut.} Keep the thirteen cells with centres $-6,\ldots,6$
and put $a=13/2$. Outside this interval within the period,
$F_v\le P_v$. Unfolding the translates gives an omitted integral
at most $2v/a$ before division by $\pi$. In the cells keep the gate
term at zero and add $8v/840^2$ to its upper bound for the other
terms, using $|x-840k|\ge(1-a/840)840|k|$.

\emph{Integer tails.} For each individual $\beta$ sequence $b_j$ use
the exact near terms $|j|\le160$. For $160<|j|\le L_0=2^{17}$
put $B_*=\sum b_j/j^2$ on this range. Bound the sum of kernels by
\[
 \frac{vB_*}{(1+a/161)^2+(v/161)^2}\quad\text{and}\quad
 \frac{vB_*}{(1-a/161)^2}.
\]
Beyond $L_0$ add only an upper error
$256v/[L_0(1-a/L_0)^2]$. In fact on $T<|j|\le2T$,
$T=2^l L_0$, the weight sum is bounded by
$6T(1+\log(3T))$ from $\sum_{n\le X}\tau(n)\le X(1+\log X)$
applied on each side. Summing the bounds after division by $T^2$
gives less than $256/L_0$.

\emph{Panels.} In each half-cell take distances $0,v,2v,4v,\ldots$
from its centre, clipping the last endpoint at $1/2$. Divide each
piece into $N=48$ equal panels. The seven equally spaced nodes,
including endpoints, have normalized weights
\[
              (41,216,27,272,27,216,41)/840 .
\]
They integrate monomials through degree seven exactly, verified by
summing the powers of $j/6$. At a panel midpoint $x$ put
$\rho^2=v^2+\operatorname{dist}(x,\Z)^2$. In the complex disc
$|z-x|\le\rho/8$ every kernel denominator varies relatively by
at most $17/64$. Each positive sum, including $1+S_v$, therefore
varies relatively by at most $17/47$. The complex integrand there
is holomorphic and bounded in modulus by $5F_v(x)$, since
$(64/30)^2<5$. Its real values on the panel are at least
$(30/64)^2 F_v(x)$. The panel half-width is at most $\rho/(2N)$.
Cauchy's estimate on the degree-seven Taylor remainder, applied
to both positive averages, gives a relative error at most
\[
   10(64/30)^2\frac{(4/N)^8}{1-4/N}
      \le64(4/N)^8=\frac1{6718464}.
\]
Divide the numerical lower and upper sums by one plus and one minus
this last bound, respectively.

\emph{Rounding.} Round positive kernels down in units of $2^{-88}$,
adding at most one unit per copy for the upper bound. The same rule
applies to $1/j^2$ in the middle tail. The combination is increasing
in $P_v,Q_v$ and decreasing in $S_v$. Round it outwards again.
The ten near sums are stored in disjoint $144$-bit fields. The code
checks that the largest total near multiplicity times $2^{88}/y$
fits one field. The grid denominator is $2^{22}\cdot6N$.
For $\pi$ use $16\arctan(1/5)-4\arctan(1/239)$ with the first
24 terms and the next alternating bound. Finally weight the five
intervals and round outwards at scale $10^{11}$. This yields the
table in Proposition~\ref{foursep}.

\section*{Reproducibility}
Run \texttt{python3 -IB anc/run.py} from the extracted source directory.
The file \texttt{windows.py} checks both rows of the opening table by
trial division and divisor counts. It uses the cell formula in
Section~\ref{wind} and checks the predicted eigenvalue intervals in
Section~\ref{circles} with rational arithmetic.
The file \texttt{verify\_integer.py} tests finite examples and bounds
from Sections 1--14. The file \texttt{four\_heights.py} recomputes the
twenty integral enclosures and the comparisons in Section~\ref{four}.
The recorded output is in \texttt{anc/verification.txt}.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the complex geometry of integers. He selected the two windows in the opening comparison to illustrate the distinction between counting twin-prime centres and locating them. He requested the accompanying verification programs and run log.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, proof review, verification programs, computations and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}